%% file: sel_paper.tex
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{theoremA}{Theorem}

\newtheorem{corollaryA}[theoremA]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\Uh}{\hat U}
\newcommand{\Vh}{\hat V}
\newcommand{\live}{\operatorname{live}}
\newcommand{\Ones}{\mathrm{Ones}}
\newcommand{\Good}{\mathrm{Good}}
\newcommand{\LTP}{\mathrm{LTP}}
\newcommand{\defect}{\operatorname{def}}
\newcommand{\LB}{\mathrm{LB}}

\makeatletter\let\tabinput\@@input\makeatother

\input{ids.tex}

\hypersetup{pdftitle={Exact sizes of networks that select the three or four largest of n elements},
  pdfauthor={Tejasvi Singh Tomar}}

\title{Exact sizes of networks that select the three or four largest of $n$ elements}
\author{Tejasvi Singh Tomar}

\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}
\date{\pubdate}

\begin{document}

\begin{abstract}
We study $(t,n)$-selection networks, which move the $t$ largest of $n$ inputs to $t$ given lines in any order, and the
least number $\Uh_t(n)$ of comparators in such a network. Alekseev showed that $\Uh_t(n)\ge(n-t)\cl{\lg(t+1)}$. For $t=2^k\ge 4$ we raise this bound by $k-1$ for 
every $n>t$, and by $2k-5$ when $t\ge 32$; as far as we know, these are the first improvements at powers of two. The
proofs follow the weights of the lines, and a pruning step of Yao extends the gain to every $t\ge 3$. For $t=3$, Yao's upper bound
$2n-5+\fl{\lg(n-3)}$ is exact for $4\le n\le 18$. For $t=4$ the new bound is $3n-11$ for all $n\ge 5$, and the value
$3n-10$ that Knuth expected is exact for $6\le n\le 12$. Their lower bounds rest on exhaustive searches at a few
sizes and on the fact that one more input costs at least two more comparators. Most of the results are also proved in
Lean~4, some through compiled checks.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Selection networks, comparator networks that move the $t$ largest of $n$ inputs to $t$ given lines, appear in Knuth's
treatment of sorting networks \cite[Sec.~5.3.4]{Knu98} and, more recently, as encodings of cardinality constraints in
SAT and constraint solving \cite{CZ10,ANORC11,KP15}. Their least size is known only in a few cases.

A comparator network on the lines $0,\dots,n-1$ is a sequence of comparators $[i{:}j]$ with $i<j$; each puts the smaller
of its two values on line $i$, its \emph{lower} line, and the larger on line $j$, its \emph{upper} line. The network \emph{selects the $t$ largest}, or is a
\emph{$(t,n)$-selector}, if for every input the $t$ largest values end on the lines $n-t,\dots,n-1$, in some order.
Following Knuth~\cite[Sec.~5.3.4]{Knu98}, $\Uh_t(n)$ denotes the least number of comparators in a $(t,n)$-selector.
Clearly $\Uh_1(n)=n-1$. Mirroring the lines and exchanging minima and maxima turns a $(t,n)$-selector into an
$(n-t,n)$-selector of the same size, so $\Uh_t(n)=\Uh_{n-t}(n)$.

Alekseev~\cite{Alek69} proved $\Uh_t(n)\ge(n-t)\cl{\lg(t+1)}$, where $\lg=\log_2$. The bound is exact for $t=2$,
where $\Uh_2(n)=2n-4$ \cite[Sec.~5.3.4]{Knu98}. When $t$ is not a power of two, Yao~\cite[Thm.~2.5]{Yao75} proved 
$\Uh_t(n)\ge\cl{\lg(t+1)}\,n+(t-2^{\fl{\lg t}})\lg n+C(t)$ for some function $C(t)$, so Alekseev's bound is not exact
for large $n$. When $t\ge 4$ is a power of two, Alekseev's bound is the best lower bound for general $n$ that we
found in the literature. For $t=3$, Yao~\cite[Thms.~2.6 and~2.7]{Yao75} (see also \cite{Yao74,Yao80}) proved
\begin{equation}\label{eq:yao}
2n-6+\cl{\lg\cl{n/3}}\;\le\;\Uh_3(n)\;\le\;2n-5+\fl{\lg(n-3)},
\end{equation}
so that $\Uh_3(n)=2n+\lg n+O(1)$, and he listed the exact value as open \cite[Sec.~2.5]{Yao75}.
Apart from the values $\Uh_3(5)=6$ and $\Uh_3(6)=8$, from which the recursion of his upper bound starts, we found no exact value of
$\Uh_3(n)$ with $n\ge 5$ in the literature. For $t=4$, Knuth's exercise 5.3.4--20, in its 2003 form \cite{KnuErr}, asks to prove $\Uh_4(n)\le 3n-10$
for $n\ge 6$. Its answer credits ``a subtle construction by M.~W. Green'' and adds ``(Equality probably holds.)'' Qu,
Tasbihi and Kschischang~\cite{QTK25} show a $(4,8)$-selector with $14$ comparators and call it conjectured-optimal.
Constructions for large $n$ go back to Alekseev and Yao; see also Pippenger~\cite{Pip91}, Jimbo and
Maruoka~\cite{JM96} and the encodings cited above. None of these works
determines $\Uh_t(n)$ outside the cases above.

\subsection*{Results}

\begin{theoremA}\label{thm:alek}
Let $t=2^k$ with $k\ge 2$. Then $\Uh_t(n)\ge(k+1)(n-t)+k-1$ for every $n\ge t+1$. In particular 
$\Uh_4(n)\ge 3n-11$ for $n\ge 5$, $\Uh_8(n)\ge 4n-30$ for $n\ge 9$, and $\Uh_{16}(n)\ge 5n-77$ for $n\ge 17$.
\end{theoremA}

\begin{theoremA}\label{thm:pow2plus}
Let $t=2^k$ with $k\ge 4$. Then $\Uh_t(n)\ge(k+1)(n-t)+2k-5$ for every $n\ge t+1$. In particular 
$\Uh_{32}(n)\ge 6n-187$ for $n\ge 33$ and $\Uh_{64}(n)\ge 7n-441$ for $n\ge 65$.
\end{theoremA}

\begin{theoremA}\label{thm:bands}
Let $t=2^k$ with $k\ge 2$. Then $\Uh_t(n)\ge(k+1)(n-t)+k-1+\LB(k)$ for every $n\ge t+1$, where $\LB(k)\ge\max(0,k-4)$ is 
the minimum~\eqref{eq:LB} of Section~\ref{sec:weights}, taken over the possible final weights of the output lines.
\end{theoremA}

\begin{corollaryA}\label{cor:general}
Let $t\ge 2$, $k=\fl{\lg t}$ and $n\ge t+1$, and let $\delta_k=\max(0,k-4)$. Then 
\begin{align*}
\Uh_t(n)&\ge(k+1)(n-t)+k-1+\delta_k+\sum_{i=0}^{t-2^k-1}\cl{\lg\cl{\tfrac{n-i}{t-i}}}\\
&\ge(n-t)\cl{\lg(t+1)}+t-2^k+k-1+\delta_k.
\end{align*}
\end{corollaryA}

Since $\cl{\lg(t+1)}=k+1$ when $t=2^k$, Theorem~\ref{thm:alek} raises Alekseev's bound by $k-1=\lg t-1$ at every 
power of two $t\ge 4$, and Theorem~\ref{thm:pow2plus} by $2k-5$ when $t\ge 32$. Theorem~\ref{thm:bands} contains
both, as $\LB(k)\ge\max(0,k-4)$, and it is stronger for $9\le k\le 20$ (Remark~\ref{rem:LB}, computed). The three proofs use only the weights of the lines, and for $t=4$, $8$, $16$, $32$ and $64$ and
$n\ge t+3$ their bounds are the best that the weights can give (Proposition~\ref{prop:wsharp}).
Corollary~\ref{cor:general} follows from Theorems~\ref{thm:alek} and~\ref{thm:pow2plus} by a pruning step of Yao. For $t=3$ the first
bound of the corollary is Yao's lower bound in \eqref{eq:yao}. For fixed $t$ that is not a power of two, Yao's bound
exceeds Alekseev's by $(t-2^k)\lg n+O(1)$, and so does the first bound of the corollary; as each term of its sum is at
least $\lg(n/t)$, it gives Yao's Theorem~2.5 for $n>t$ with $C(t)=k-1+\delta_k-(k+1)t-(t-2^k)\lg t$. The second bound is weaker for
large $n$, but it adds $t-2^k+k-1+\delta_k$ to Alekseev's bound for every $n>t$. This is at least $1$ for $t\ge 3$, so for $n>t$
Alekseev's bound is exact only when $t\le 2$. Both bounds are attained at $n=t+1$ for $2\le t\le 7$, where
$\Uh_t(t+1)=\Uh_1(t+1)=t$. For $t=4$, Theorem~\ref{thm:alek} and the bound of Knuth's exercise show that $\Uh_4(n)$ 
is $3n-11$ or $3n-10$ for every $n\ge 6$ (Corollary~\ref{cor:u4}), and Theorem~\ref{thm:u4} below decides between
them for $n\le 12$.

For $t=3$ and $t=4$ we determine $\Uh_t(n)$ for small $n$.

\begin{theorem}\label{thm:u3}
$\Uh_3(n)=2n-5+\fl{\lg(n-3)}$ for $4\le n\le 18$. In particular $\Uh_3(n)=2n-2$ for $11\le n\le 18$.
\end{theorem}

\begin{theorem}\label{thm:u3low}
$\Uh_3(n)\ge 2n-2$ for every $n\ge 11$.
\end{theorem}

The bound $2n-2$ of Theorem~\ref{thm:u3low} minus the lower bound in \eqref{eq:yao} is $4-\cl{\lg\cl{n/3}}$: $2$ for
$n=11,12$, $1$ for $13\le n\le 24$, $0$ for $25\le n\le 48$, and negative from $n=49$ on. Beyond Theorem~\ref{thm:u3}, it is new only for $19\le n\le 24$, where it leaves
$\Uh_3(n)\in\{2n-2,2n-1\}$ (Table~\ref{tab:u3}).

\begin{theorem}\label{thm:u4}
$\Uh_4(n)=3n-10$ for $6\le n\le 12$.
\end{theorem}

For $n=8$ this settles the conjecture of Qu, Tasbihi and Kschischang, and for $7\le n\le 12$ it confirms Knuth's
expectation. The case $n=6$ was known, since $\Uh_4(6)=\Uh_2(6)=8$, and $\Uh_4(7)=\Uh_3(7)=11$ follows from
Theorem~\ref{thm:u3}. For $n=11$ and $n=12$ the step from the bound $3n-11$ of Theorem~\ref{thm:alek} to $3n-10$ rests 
on the searches of Section~\ref{sec:search} alone.

\begin{lemma}[step lemma]\label{lem:step}
If $t\ge 2$ and $n\ge t+1$, then $\Uh_t(n)\ge\Uh_t(n-1)+2$.
\end{lemma}

The lemma is the analogue for $\Uh_t$ of Knuth's inequality $\Vh_3(n)\ge\Vh_3(n-1)+2$ for $n\ge 4$, where $\Vh_3(n)$ is
the least size of a network that moves the third largest of $n$ inputs to a given line
\cite[answer to exercise 5.3.4--20(a)]{KnuErr}. We prove the lemma in Section~\ref{sec:step} by a different argument.
Applied repeatedly from $n=t$, it yields Alekseev's bound $2(n-t)$ for $t=2,3$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & Alekseev $2(n-3)$ & Yao's lower bound & $\Uh_3(n)$ & Yao's upper bound \\
\midrule
\tabinput tab_u3.tex
\bottomrule
\end{tabular}
\caption{The values of $\Uh_3(n)$ for $n\le 18$ (Theorem~\ref{thm:u3}) and the lower bound of
Theorem~\ref{thm:u3low} for $19\le n\le 24$, with the bounds in \eqref{eq:yao}.}
\label{tab:u3}
\end{table}

For $t=3$ the upper bounds come from Yao's construction \cite[Thm.~2.7]{Yao75}. For $t=4$, the bound
$\Uh_4(n)\le 3n-10$ is Knuth's exercise \cite[answer to exercise 5.3.4--20(b)]{KnuErr}. Our upper bounds for $8\le n\le 12$ are the optimal networks that our
searches output, checked on all inputs (Section~\ref{sec:upper}); those for $n=6,7$ come from $\Uh_4(n)=\Uh_{n-4}(n)$.
The lower bounds for $t=3$ need only two exhaustive searches, at $n=7$ and $n=11$. These are the sizes $n=2^j+3$ with
$5<n\le 18$, at which Yao's upper bound grows by three; at $n=5$ no search is needed, since $\Uh_3(5)=\Uh_2(5)$ is
known. Lemma~\ref{lem:step} yields the rest. For $t=4$, by contrast, each $n$ needs its own search, which raises
the bound $3n-11$ of Theorem~\ref{thm:alek} to $3n-10$. 

Section~\ref{sec:prelim} reduces selection to a finite problem on the inputs of weight $t$,
Section~\ref{sec:upper} gives the upper bounds, and Section~\ref{sec:step} proves Lemma~\ref{lem:step}.
Section~\ref{sec:weights} proves Theorems~\ref{thm:alek}--\ref{thm:bands} by following the weights of the lines 
in time order, bounds what this method can give (Proposition~\ref{prop:wsharp}), and derives
Corollary~\ref{cor:general} with a pruning step of Yao that mirrors the proof of Lemma~\ref{lem:step}.
Section~\ref{sec:search} describes the searches and their certificates, and Section~\ref{sec:proofs} proves
Theorems~\ref{thm:u3}--\ref{thm:u4}. Section~\ref{sec:blocks} reduces Yao's question to the sizes $2^j+3$ and gives an
exact criterion for each of them. Section~\ref{sec:ltp} tests lead-pattern potentials for $t=3$ on the inputs of
weights $2$ and $3$, and Section~\ref{sec:lean} describes the formal proofs.

\section{Preliminaries}\label{sec:prelim}

The comparators $[i{:}j]$ of Section~\ref{sec:intro}, with $i<j$, are \emph{standard}. A \emph{generalized} comparator
$(a,b)$, with $a\ne b$, puts the smaller value on line $a$ and the larger on line $b$.
A network of generalized comparators can be untangled into a standard network of the same size whose output is the
original output with the lines permuted; this is well known (see \cite[Sec.~5.3.4]{Knu98}).
Comparator networks commute with monotone maps of the values, so they are determined by their action on $0$-$1$
inputs, which they map to $0$-$1$ vectors of the same weight. For $0\le t\le n$ let $V_{n,t}\subseteq\{0,1\}^n$ be the
set of the $\binom nt$ vectors of weight $t$, and write $\mathbf 1_{\mathrm{top}}$ for the vector with ones exactly on
the lines $n-t,\dots,n-1$.

\begin{lemma}\label{lem:layer}
A standard network is a $(t,n)$-selector if and only if it maps every vector of $V_{n,t}$ to
$\mathbf 1_{\mathrm{top}}$.
\end{lemma}

\begin{proof}
The condition is necessary. Conversely, let $x$ be a $0$-$1$ input of weight $w$. If $w\le t$, choose $y\ge x$ in
$V_{n,t}$; by monotonicity the output of $x$ is at most $\mathbf 1_{\mathrm{top}}$ in every coordinate, so its ones are on the top $t$
lines. If $w\ge t$, choose $y\le x$ in $V_{n,t}$; then the top $t$ lines of the output of $x$ carry ones. So on every
$0$-$1$ input the top $t$ lines end with $\min(w,t)$ ones, and applying this, for every threshold $\theta$, to
the input with a $1$ exactly where $x$ is at least $\theta$ shows that the $t$ largest values of any input end on the top $t$ lines.
\end{proof}

\begin{lemma}\label{lem:gen}
$\Uh_t(n)$ is the least number of generalized comparators in a network that maps $V_{n,t}$ to a single vector.
\end{lemma}

\begin{proof}
A $(t,n)$-selector maps $V_{n,t}$ to $\mathbf 1_{\mathrm{top}}$ by Lemma~\ref{lem:layer}. Conversely, untangle a
generalized network that maps $V_{n,t}$ to a single vector. The resulting standard network maps $V_{n,t}$ to a single
vector as well. Every standard comparator fixes $\mathbf 1_{\mathrm{top}}\in V_{n,t}$, so that vector is
$\mathbf 1_{\mathrm{top}}$, and Lemma~\ref{lem:layer} applies.
\end{proof}

Thus $\Uh_t(n)$ is the length of a shortest path from $V_{n,t}$ to a singleton, where a generalized comparator $(a,b)$
acts on a set $S$ of vectors by moving, in each vector, a $1$ on line $a$ to line $b$ when line $b$ holds a $0$. The
distance from $S$ to a singleton does not change when the lines are permuted. For a set $S$ of vectors of weight $t$,
let $\live(S)$ be the number of lines that carry a $1$ in some vector of $S$.

\begin{lemma}\label{lem:lb}
A generalized network that maps $S$ to a single vector has at least $\max(\live(S)-t,\cl{\lg|S|})$ comparators.
\end{lemma}

\begin{proof}
Two vectors with the same image under $(a,b)$ agree outside $\{a,b\}$ and read $10$ and $01$ on $(a,b)$, so a comparator
at most halves $|S|$. Only line $a$ can lose all its ones, so a comparator lowers $\live$ by at most one, and the final
singleton has $\live=t$.
\end{proof}

\section{Upper bounds}\label{sec:upper}

Yao's recursion \cite[Thm.~2.7]{Yao75} compares the inputs in pairs, finds the largest of the $\fl{n/2}$ smaller
elements of the pairs, and selects the three largest among the larger elements of the pairs, the unpaired input if $n$
is odd, and that largest smaller element. At most one smaller element is among the three largest inputs, since the
larger element of its pair is larger still, and if there is one it is the largest smaller element: a larger one would
bring a fourth value with its partner. Hence
\[
\Uh_3(n)\le\Uh_3(\cl{n/2}+1)+2\fl{n/2}-1,
\]
and starting from $\Uh_3(3)=0$ it yields the upper bound in \eqref{eq:yao} (Yao starts from $\Uh_3(5)$ and
$\Uh_3(6)$). We untangled the recursion into standard networks for $4\le n\le 18$, with
$3,6,8,11,13,\allowbreak 15,17,20,22,\allowbreak 24,26,28,30,\allowbreak 32,34$ comparators. They are in the supplement~\cite{Supp}, and each was checked
on all $2^n$ inputs of $0$s and $1$s by three independent programs.

For $t=4$ we know Green's construction only through Knuth's answer, which shows it for $n=11$. The searches of
Section~\ref{sec:search} output optimal $(4,n)$-selectors for $8\le n\le 12$, and an independent checker verified one for
each $n$ on all $2^n$ inputs. One for $n=8$ is
\[
[0{:}4]\,[6{:}7]\,[0{:}5]\,[1{:}2]\,[4{:}6]\,[0{:}4]\,[2{:}6]\,[1{:}5]\,[5{:}7]\,[3{:}5]\,[2{:}3]\,[3{:}5]\,[1{:}3]\,[3{:}4],
\]
which moves the four largest of eight inputs to the lines $4,\dots,7$.

\section{The step lemma}\label{sec:step}

Let $N$ be a standard network on $n$ lines. Give line $i$ a value smaller than all other inputs; this minimum stays the
minimum, and each comparator that meets it moves it to its lower line. Call the comparators that meet it the
\emph{path} of $i$, and its length $L(i)$.

\begin{lemma}\label{lem:killer}
If $N$ is a $(t,n)$-selector with $t\ge 2$ and $n\ge t+1$, then $L(i)\ge 2$ for some line $i$.
\end{lemma}

\begin{proof}
Suppose $L(i)\le 1$ for every line $i$.

(a) Every line is used. If line $l$ is not, its output is its input. The input with a single $1$ on line $l$ has weight
$1\le t$, so $l\ge n-t$, and the input with a single $0$ on line $l$ has weight $n-1\ge t$, so its $0$, the minimum, must
end below $n-t$, and $l<n-t$.

(b) Let $c$ be the first comparator on line $i$. It meets the minimum entered on $i$, which then sits on the lower
line of $c$. As $L(i)=1$, no later comparator uses that line. We say that $c$ \emph{kills} its lower line. The minimum
entered on $i$ ends there, so the killed line lies below $n-t$.

(c) No comparator $c=[a{:}d]$ is the first comparator on both of its lines. Otherwise line $a$ is never used after $c$
by (b), its output is the minimum of the inputs on $a$ and $d$, and the input with ones on $a$ and $d$, of weight
$2\le t$, ends with a $1$ on line $a<n-t$.

(d) Distinct comparators kill distinct lines: if $c$ comes before $c'$ and both kill line $a$, then $c'$ uses $a$ after
$c$, against (b).

By (a), (c) and (d), the first comparators of the $n$ lines are $n$ distinct comparators that kill $n$ distinct lines,
all below $n-t<n$. This is impossible.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:step}]
Let $N$ be an optimal $(t,n)$-selector and choose $i$ with $L(i)\ge 2$ by Lemma~\ref{lem:killer}. On inputs in which
line $i$ carries the minimum, a comparator of the path that receives the minimum on its lower line changes nothing,
and one that receives it on its upper line exchanges its two values. Delete the comparators of the first kind, and move
the exchanges to the end of the network by renaming the lines of the later comparators. What remains is a generalized
network $G$ with $|N|-L(i)$ comparators that never uses line $i$, followed by a permutation of the lines. Since
$n-1\ge t$, the minimum is not among the $t$ largest values, so $G$ restricted to the other $n-1$ lines maps the $t$
largest of its inputs to $t$ fixed lines. By Lemma~\ref{lem:gen}, $\Uh_t(n-1)\le|N|-L(i)\le\Uh_t(n)-2$.
\end{proof}

\begin{remark}\label{rem:nostructural}
For $t\ge 4$, a step $\Uh_t(n)\ge\Uh_t(n-1)+3$ cannot follow from minimum paths alone: there are $(t,n)$-selectors in
which the minimum, entered on any line, meets exactly two comparators. Let $n=2m$ with $m\ge t$, and use generalized
comparators; untangling gives a standard network with the same size and the same minimum paths. (1) Apply $(2i,2i+1)$
for $0\le i<m$, and call $2i$ a \emph{zero line} and $2i+1$ a \emph{free line}. (2) For each zero line $z$ in turn,
sort the $m$ free lines among themselves by a bubble sort, so that the free line $h$ of rank $m-t+1$ holds a $1$ exactly
when the free lines hold at least $t$ ones, and then apply $(z,h)$. (3) Sort the free lines once more and take the top
$t$ of them as the outputs. The network has $2m+(m+1)\binom m2$ comparators.

The minimum entered on line $2i$ or $2i+1$ meets $(2i,2i+1)$ and moves to the zero line $2i$, which no comparator uses
before $(2i,h)$. It meets this second comparator and stays on $2i$: on the input with this single $0$ the free lines
hold $m\ge t$ ones, so $h$ holds a $1$. After that, line $2i$ is never used again.

The network selects. As in Lemma~\ref{lem:layer}, it suffices to consider a $0$-$1$ input of weight $w$. Comparators
among the free lines permute their values, and $(z,h)$ changes values only when $z$ holds a $1$ and $h$ a $0$, in which
case it moves that $1$ to the free side; so the number of ones on the free lines never decreases. If $w\le t$, then
whenever a zero line $z$ still holds a $1$ at its comparator $(z,h)$, the free lines hold at most $w-1\le t-1$ ones, so
$h$ holds a $0$ and the $1$ moves to $h$. Every zero line then ends with a $0$, all $w$ ones lie on free lines, and step
(3) puts them on the outputs. If $w\ge t$, either some comparator $(z,h)$ finds at least $t$ ones on the free lines,
which stay there, or every $1$ of the zero lines moves to the free side; either way the free lines end with at least $t$
ones, and step (3) puts ones on all $t$ outputs. We also checked these networks on all inputs for $t=4$ with
$n=10,12,14$ (with $70$, $117$ and $182$ comparators), for $t=5$ with $n=14$, and for $t=7$ with $n=16$.

Any proof of Knuth's equality $\Uh_4(n)=3n-10$ along these lines must therefore use the size of the network
(Proposition~\ref{prop:sizeaware}).
\end{remark}

\section{Weights in time order: bounds for all $n$}\label{sec:weights}

We run a network on all $0$-$1$ inputs at once and keep one number for each line.
At every moment a line carries a monotone Boolean function $f$ of the input, and a comparator replaces the functions
$f$ and $g$ on its two lines by $f\wedge g$ on the line that receives the smaller value and $f\vee g$ on the other.
Let $w(f)$ be the least number of ones in an input on which $f$ is $1$, let $W(f)=\min(w(f),t+1)$, and call
$\cl{\lg W(f)}$ the \emph{level} of the line. The \emph{potential} of the network at a given moment is the sum of the
levels of its lines. Generalized comparators are allowed, and so are output lines other than the top $t$ lines: the 
potential does not depend on which line of a comparator receives the smaller value, and the proof of
Theorem~\ref{thm:alek} below uses the output lines only through Lemma~\ref{lem:weights}(c). Hence that proof applies
verbatim to every generalized network that moves the $t$ largest values to $t$ fixed lines, and by
Lemma~\ref{lem:gen} the least size of such a network is $\Uh_t(n)$.

\begin{lemma}\label{lem:weights}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $W(f)=a\le b=W(g)$, then $W(f\vee g)=a$ and $b\le W(f\wedge g)\le\min(a+b,t+1)$.
\item Every comparator raises the potential by at most $1$.
\item At the end of a $(t,n)$-selector with $n\ge t$, every line other than the $t$ output lines has $W=t+1$, and
every output line has $W\le t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $f\vee g$ is $1$ exactly where $f$ or $g$ is, so $w(f\vee g)=\min(w(f),w(g))$. An input on which
$f\wedge g$ is $1$ makes both functions $1$, so $w(f\wedge g)\ge\max(w(f),w(g))$. If $x$ and $y$ are inputs of
weights $w(f)$ and $w(g)$ with $f(x)=g(y)=1$, then both functions are $1$ on $x\vee y$, since they are monotone, so
$w(f\wedge g)\le w(f)+w(g)$. The cap at $t+1$ keeps these relations. (b) By (a) the new levels are $\cl{\lg a}$ and
$\cl{\lg c}$ for some $c$ with $b\le c\le\min(2b,t+1)$, so the potential grows by
$\cl{\lg c}-\cl{\lg b}\le\cl{\lg 2b}-\cl{\lg b}=1$. (c) On an input with at most $t$ ones, all the ones are among the
$t$ largest values and end on the output lines, so every other line holds $0$; hence $w\ge t+1$ on those lines. On an
input with exactly $t$ ones every output line holds $1$, so $w\le t$ on the output lines.
\end{proof}

At the start every line carries one input variable, of weight $1$ and level $0$. Call the amount by which a
comparator falls short of raising the potential by $1$ its \emph{waste}. For a $(t,n)$-selector with $s$ comparators,
let $\sigma$ be the total waste and $\varepsilon$ the sum of the levels of the output lines at the end. Lemma~\ref{lem:weights}
then gives
\begin{equation}\label{eq:waste}
s=(n-t)\cl{\lg(t+1)}+\sigma+\varepsilon,\qquad\sigma\ge 0,\ \varepsilon\ge 0,
\end{equation}
and with it Alekseev's bound.

Lemma~\ref{lem:weights}(a) describes a comparator by the multiset of the weights of its two lines: they change from
$a\le b$ to $a$ and $c$, where $b\le c\le\min(a+b,t+1)\le 2b$. We say that the comparator \emph{lifts} the weight $b$ 
to $c$, and call $a$ its \emph{helper}; if $a=b$, either weight may be taken as the lifted one. The comparator raises
the potential by $\cl{\lg c}-\cl{\lg b}$, which is $0$ or $1$; we call this its \emph{gain}, so that its waste is $1$
minus its gain. These are statements about weights, not lines: the line that carried $b$ may receive $f\vee g$ and
leave the comparator with the smaller weight $a$. We therefore follow each of the $n$ weights through the network as
an entry of the multiset, which starts at $1$ and changes only when it is lifted.

For $j\ge 1$ let $Q_j=\{2^{j-1}+1,\dots,3\cdot 2^{j-1}\}$, so that $Q_1=\{2,3\}$, $Q_2=\{3,\dots,6\}$ and
$Q_3=\{5,\dots,12\}$. The weights of level $j$, from $2^{j-1}+1$ to $2^j$, lie in $Q_j$, and $Q_i$ and $Q_j$ are
disjoint if $|i-j|\ge 2$. A comparator \emph{empties} $Q_j$ if some line has a weight in $Q_j$ before it and no line
has one after it.

\begin{lemma}\label{lem:classes}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a comparator of gain $1$ lifts a weight $b\in Q_j$ to a weight $c\notin Q_j$, then its helper lies in $Q_j$.
\item A comparator empties at most one of the sets $Q_j$.
\item A weight $v\ge 2$ lies in at most $\cl{\lg v}$ of the sets $Q_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $a$ be the helper. Since $c\ge b>2^{j-1}$ and $c\notin Q_j$, we have $c>3\cdot 2^{j-1}$. If $b\le 2^j$, then
$a\ge c-b>3\cdot 2^{j-1}-2^j=2^{j-1}$. Otherwise $b$ has level $j+1$, so $c$ has level $j+2$, as the gain is $1$; then
$c>2^{j+1}$ and $a\ge c-b>2^{j+1}-3\cdot 2^{j-1}=2^{j-1}$. In both cases $2^{j-1}<a\le b\le 3\cdot 2^{j-1}$.
(b) The comparator changes one weight of the multiset, $b$ to $c$, so it can empty only sets that contain $b$. At most
two sets contain $b$, and if two do, they are $Q_j$ and $Q_{j+1}$ for some $j$, and $2^j<b\le 3\cdot 2^{j-1}$. Then
$2^j<c\le 2b\le 3\cdot 2^j$, so $c$ lies in $Q_{j+1}$, and $Q_{j+1}$ is not emptied.
(c) The weight $v$ lies in at most two of the sets, and if it lies in $Q_j$, then $v>2^{j-1}$, so $\cl{\lg v}\ge j$.
So if $v$ lies in two sets, $Q_j$ and $Q_{j+1}$, then $\cl{\lg v}\ge j+1\ge 2$, and if it lies in one, then
$\cl{\lg v}\ge 1$, as $v\ge 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alek}]
Let $t=2^k$ with $k\ge 2$, so that the cap $t+1$ has level $k+1$. We use the sets $Q_1,\dots,Q_{k-1}$, which lie in 
$\{2,\dots,3t/4\}$; by Lemma~\ref{lem:weights}(c), a line that has a weight in one of them at the end is an output
line. At each moment and for $1\le j\le k-1$, let $\chi_j=1$ if some line had a weight in $Q_j$ at an earlier moment
and no line has one now, and $\chi_j=0$ otherwise. Let $\Phi$ be the potential plus $\chi_1+\dots+\chi_{k-1}$. At the
start every weight is $1$, so $\Phi=0$.

Each comparator raises $\Phi$ by at most $1$. Indeed, $\chi_j$ can rise only at a comparator that empties $Q_j$. If no
$\chi_j$ rises, $\Phi$ rises by at most the gain, which is at most $1$. If $\chi_j$ rises, the comparator lifts the
last weight in $Q_j$ to a weight outside $Q_j$, and its helper is not in $Q_j$; so its gain is $0$ by
Lemma~\ref{lem:classes}(a), and no other $\chi_i$ rises, by Lemma~\ref{lem:classes}(b).

Since $n\ge t+1$, some line has weight $t+1$ at the end, by Lemma~\ref{lem:weights}(c). As an entry of the multiset, this weight
started at $1$, of level $0$, and each lift raised its level by at most $1$, since $c\le 2b$. So for each $j\le k-1$
it had level $j$ at some moment, and then it lay in $Q_j$. Hence, at the end, for each $j\le k-1$ either $\chi_j=1$ or
some output line has a weight in $Q_j$. By Lemma~\ref{lem:classes}(c), the weight of an output line lies in at most as
many of the sets as its level, so $\varepsilon$, the sum of the levels of the output lines, is at least the number of
sets $Q_j$ with $j\le k-1$ that still contain a weight. Therefore $\varepsilon+\chi_1+\dots+\chi_{k-1}\ge k-1$, and at
the end
\[
\Phi=(n-t)(k+1)+\varepsilon+\chi_1+\dots+\chi_{k-1}\ge(n-t)(k+1)+k-1.
\]
As $\Phi$ starts at $0$ and each comparator raises it by at most $1$, the network has at least this many comparators.
\end{proof}

In the notation of \eqref{eq:waste}, the proof shows that $\sigma\ge\chi_1+\dots+\chi_{k-1}$ at the end, and hence
$\sigma+\varepsilon\ge k-1$.

The proof uses only the weights and Lemma~\ref{lem:weights}, so it holds in the following \emph{weight model}. A 
state is a multiset of $n$ weights, at the start all equal to $1$; a move replaces two weights $a\le b$ by $a$ and some
$c$ with $b\le c\le\min(a+b,t+1)$; and a final state has $n-t$ weights equal to $t+1$ and $t$ weights at most $t$.
Gain, waste, $\sigma$, $\varepsilon$ and $\Phi$ are defined as before. By Lemma~\ref{lem:weights}, every
$(t,n)$-selector gives a sequence of as many moves from the start to a final state, with the same $\sigma$ and
$\varepsilon$, and the proof of Theorem~\ref{thm:alek} shows that $\sigma+\varepsilon\ge k-1$ for every such sequence.

To go further, fix such a sequence, for $t=2^k$ with $k\ge 2$, and let $F$ be the multiset of its $t$ output weights 
at the end. By the proof of Theorem~\ref{thm:alek}, every set $Q_j$ with $j\le k-1$ has been entered by the end, and
at the end these sets hold only output weights. Let $D$ be the total amount by which the moves fall short of raising
$\Phi$ by $1$, and let $q(F)$ be the number of sets $Q_j$, $j\le k-1$, that contain a weight of $F$. Then $\Phi$ ends
at $(n-t)(k+1)+\varepsilon+k-1-q(F)$, the number of moves is this value plus $D$, and \eqref{eq:waste} gives
\begin{equation}\label{eq:split}
\sigma+\varepsilon=k-1+f(F)+D,\qquad\text{where}\quad f(F)=\sum_{v\in F}\cl{\lg v}-q(F)\ge 0
\end{equation}
by Lemma~\ref{lem:classes}(c). Call a move \emph{idle} if it has gain $0$ and empties no set $Q_j$ and enters none;
such a move adds $1$ to $D$. For $1\le j\le k-1$ let $S_j=\{3\cdot 2^{j-1}+1,\dots,2^{j+1}\}$, the upper part of
level $j+1$. These sets are disjoint; $S_j$ lies in $Q_{j+1}$ if $j\le k-2$, and $S_{k-1}$ meets none of the sets
$Q_1,\dots,Q_{k-1}$. So a move that lifts a weight of $S_j$ to a weight of $S_j$ is idle.

\begin{lemma}\label{lem:band}
Let $1\le j\le k-1$, suppose that no output weight lies in $Q_j\cup S_j$, and let $A$ be the largest output weight
with $A\le 2^{j-1}$. Then $A$ exists, and at least $\max\bigl(0,\cl{(2^{j-1}+1)/A}-2\bigr)$ moves lift a weight of
$S_j$ to a weight of $S_j$.
\end{lemma}

\begin{proof}
The set $Q_j$ has been entered and holds no output weight, so it is empty at the end. Let $\tau$ be the last move that
empties it; after $\tau$ no weight enters $Q_j$. The move $\tau$ lifts the last weight $b$ of $Q_j$ to some
$c\notin Q_j$, and its helper $a$ is not in $Q_j$. Then $c>3\cdot 2^{j-1}$, and $a\le 2^{j-1}$, as
$a\le b\le 3\cdot 2^{j-1}$ and $a\notin Q_j$; so $c\le a+b\le 2^{j+1}$, and $c\in S_j$.

After $\tau$, a weight $w\le 2^{j-1}$ stays at most $2^{j-1}$, since a lift takes it to at most $2w\le 3\cdot 2^{j-1}$
and the weights from $2^{j-1}+1$ to $3\cdot 2^{j-1}$ form $Q_j$. So it ends as an output weight, and it is at most $A$
at every moment after $\tau$. The helper $a$ is such a weight, so $A$ exists and $a\le A$. It follows that after
$\tau$ no weight enters $S_j$, as it would have to come from $Q_j$ or from a weight at most $2^{j-1}$; and as $S_j$
holds no output weight and $2^{j+1}\le t$, it is empty at the end.

While $S_j$ is not empty after $\tau$, let $m$ be its least weight; $m$ never decreases. A weight $m$ can be lifted
only with a helper at most $m$, which is a weight at most $A$ or another weight $m$. So $m$ changes only at a move
that lifts the last weight $m$, with a helper at most $A$, to at most $m+A$. If $m\le 2^{j+1}-A$, the lifted weight
stays in $S_j$, so the move lifts a weight of $S_j$ to a weight of $S_j$, and $m$ rises by at most $A$. Just after
$\tau$, $m\le c\le 3\cdot 2^{j-1}+A$, and $m$ exceeds $2^{j+1}-A$ before $S_j$ becomes empty, since the last weight
to leave $S_j$ is lifted with a helper at most $A$. Hence $m$ rises at least
$\cl{(2^{j-1}+1-2A)/A}=\cl{(2^{j-1}+1)/A}-2$ times while $m\le 2^{j+1}-A$, each time at a move that lifts a weight
of $S_j$ to a weight of $S_j$.
\end{proof}

For a multiset $F$ of weights in $\{1,\dots,t\}$, let $J(F)$ be the set of indices $j\le k-1$ such that no weight of $F$
lies in $Q_j\cup S_j$, and for $j\in J(F)$ let $A_j(F)$ be the largest weight of $F$ that is at most $2^{j-1}$. Let
\begin{equation}\label{eq:LB}
\LB(k)=\min_F\Bigl(f(F)+\sum_{j\in J(F)}\max\bigl(0,\cl{(2^{j-1}+1)/A_j(F)}-2\bigr)\Bigr),
\end{equation}
the minimum over the multisets $F$ of $t$ weights in $\{1,\dots,t\}$ for which $A_j(F)$ exists for every $j\in J(F)$.

\begin{proof}[Proof of Theorem~\ref{thm:bands}]
Let $F$ be the output weights of a sequence of moves of the weight model to a final state. By Lemma~\ref{lem:band},
$A_j(F)$ exists for every $j\in J(F)$, and at least $\max(0,\cl{(2^{j-1}+1)/A_j(F)}-2)$ idle moves lift a weight of
$S_j$ to a weight of $S_j$. These moves are distinct for distinct $j$, as the sets $S_j$ are disjoint, and each adds $1$
to $D$. By \eqref{eq:split}, $\sigma+\varepsilon\ge k-1+\LB(k)$, and Lemma~\ref{lem:weights} turns this into the bound
on $\Uh_t(n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pow2plus}]
Let $k\ge 4$. By the proof of Theorem~\ref{thm:bands} it suffices to show that the expression minimized in
\eqref{eq:LB} is at least $k-4$ for every $F$; we use only its term $j=k-1$. For a weight $v$ let $d(v)$ be $\cl{\lg v}$
minus the number of sets $Q_j$, $j\le k-1$, that contain $v$; then $f(F)\ge\sum_{v\in F}d(v)$, and each term is
nonnegative by Lemma~\ref{lem:classes}(c). We have $d(1)=d(2)=0$. If $2^{i-1}<v\le 2^i$ with $2\le i\le k-1$, then
$d(v)=i-2$ if $v\le 3\cdot 2^{i-2}$, and $d(v)=i-1$ otherwise; and if $2^{k-1}<v\le 2^k$, then $d(v)=k-1$ if
$v\le 3\cdot 2^{k-2}$, and $d(v)=k$ otherwise.

Let $h=2^{k-2}$, so that $Q_{k-1}=\{h+1,\dots,3h\}$ and $S_{k-1}=\{3h+1,\dots,4h\}$. If $F$ has a weight in
$Q_{k-1}$, this weight has $d\ge k-3$, and if $F$ has a weight in $S_{k-1}$, it has $d=k$. Otherwise $k-1\in J(F)$,
and with $A=A_{k-1}(F)\le h$ the expression is at least $d(A)+\max(0,\cl{(h+1)/A}-2)$. If $A=1$, this is
$h-1\ge k-4$. Otherwise $2^{i-1}<A\le 2^i$ for some $i$ with $1\le i\le k-2$; let $e=k-i\ge 2$. If
$A\le 3\cdot 2^{i-2}$, then $d(A)=k-e-2$ and $(h+1)/A>2^e/3$, and $k-e-2+\cl{2^e/3}-2$ is $k-4$ for $e=2,3$ and at
least $k-2$ for $e\ge 4$. If $A>3\cdot 2^{i-2}$, then $d(A)=k-e-1$ and $(h+1)/A>2^{e-2}$, so that the expression is at
least $k-e-1+2^{e-2}-1\ge k-3$.
\end{proof}

\begin{remark}\label{rem:LB}
In \eqref{eq:LB}, $f(F)$, $J(F)$ and the comparisons with $2^{j-1}$ depend on a weight only through the half of its
level in which it lies, and each term of the sum decreases as $A_j(F)$ grows; so only the largest weight of $F$ in each
half-level matters, and $\LB(k)$ is a minimum over finitely many sets. Two programs in the supplement~\cite{Supp},
written separately, compute it; these values are computed, not formalized:
\begin{center}\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l*{19}{c}@{}}
$k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\
$\LB(k)$ & 0 & 0 & 0 & 1 & 2 & 3 & 4 & 6 & 8 & 10 & 12 & 15 & 18 & 21 & 24 & 28 & 32 & 36 & 40
\end{tabular}
\end{center}
So $\LB(k)=\max(0,k-4)$ for $k\le 8$, and for $9\le k\le 20$ Theorem~\ref{thm:bands} is stronger than
Theorem~\ref{thm:pow2plus}, by $\LB(k)-(k-4)$, which grows from $1$ to $24$ in the table; for $t=512$ it gives
$\Uh_t(n)\ge 10n-5106$. For $k\ge 2$, Corollary~\ref{cor:general} holds as well with $\LB(k)$ in place of
$\delta_k$, by the same proof.
\end{remark}

We write $m\times(a,b\to c)$ for $m$ moves that each lift a weight $b$ to $c$ with a helper $a$.

\begin{proposition}\label{prop:wsharp}
Let $t=2^k$. In the weight model, the least value of $\sigma+\varepsilon$ over all sequences of moves to a final state
is $k-1$ for $k=2,3,4$, for every $n\ge 5$, $9$ and $18$ respectively, $5$ for $k=5$ and every $n\ge 34$, and $7$ for
$k=6$ and every $n\ge 67$.
\end{proposition}

\begin{proof}
Theorems~\ref{thm:alek} and~\ref{thm:pow2plus} give the lower bounds. The following sequences reach them; in each,
one checks move by move that the helpers are present and every move is allowed, and that the last state is a final
state.
For $k=2$: $(n-3)\times(1,1\to 2)$, $(n-4)\times(2,2\to 4)$ and $(n-4)\times(1,4\to 5)$, with no waste and the
output weights $1,1,1,2$. For $k=3$: $(n-7)\times(1,1\to 2)$, $(n-7)\times(1,2\to 3)$, $(n-8)\times(3,3\to 6)$ and
$(n-8)\times(3,6\to 9)$, with no waste and the output weights seven times $1$ and once $3$. For $k=4$:
$(n-15)\times(1,1\to 2)$, $2\times(2,2\to 4)$, $(n-17)\times(1,2\to 3)$, $(4,4\to 8)$, $(3,4\to 6)$,
$(n-18)\times(3,3\to 6)$, $(n-17)\times(3,6\to 9)$, $(n-17)\times(8,9\to 17)$, and $(3,8\to 11)$, $(3,11\to 14)$,
$(3,14\to 17)$, with waste $1$ (the move $11\to 14$) and the output weights fifteen times $1$ and once $3$. For $k=5$:
$(n-30)\times(1,1\to 2)$, $3\times(2,2\to 4)$, $2\times(4,4\to 8)$ and $(8,8\to 16)$; then, $n-34$ times, the moves
$(1,2\to 3)$, $(2,3\to 5)$, $(4,5\to 9)$, $(8,9\to 17)$, $(16,17\to 33)$ on one weight $2$; and $(2,4\to 6)$,
$(6,8\to 11)$, $(6,11\to 17)$, $(16,17\to 33)$, $(6,16\to 22)$, $(6,22\to 28)$, $(6,28\to 33)$, with waste $1$ (the
move $22\to 28$) and the output weights thirty times $1$, once $2$ and once $6$, so that $\varepsilon=4$. For $k=6$:
$(n-62)\times(1,1\to 2)$, $4\times(2,2\to 4)$, $(1,2\to 3)$, $3\times(4,4\to 8)$, $(3,4\to 6)$, $(3,6\to 9)$,
$2\times(8,8\to 16)$, $(8,9\to 17)$ and $(16,16\to 32)$; then, $n-67$ times, the moves $(1,2\to 3)$, $(3,3\to 6)$,
$(3,6\to 9)$, $(8,9\to 17)$, $(16,17\to 33)$, $(32,33\to 65)$ on one weight $2$; and $(3,8\to 11)$, $(16,17\to 33)$,
$(11,16\to 22)$, $(11,22\to 33)$, $2\times(32,33\to 65)$, $(11,32\to 43)$, $(11,43\to 54)$, $(11,54\to 65)$, with
waste $1$ (the move $43\to 54$) and the output weights sixty-two times $1$, once $3$ and once $11$.
\end{proof}

Hence, at the sizes $n$ of Proposition~\ref{prop:wsharp}, no argument that uses only these properties of the
weights can improve Theorem~\ref{thm:alek} for $t=4$, $8$ and $16$, or Theorem~\ref{thm:pow2plus} for $t=32$ and
$t=64$. For $k\ge 7$ we know only the lower bound $k-1+\LB(k)$ of Theorem~\ref{thm:bands}.

The pruning step behind Corollary~\ref{cor:general} is Yao's. His selectors collect the $t$ smallest values, and his 
proof of $\Uh_3(n)\ge 2n-6+\cl{\lg\cl{n/3}}$ follows the smallest value and prunes a $(3,n)$-selector to a
$(2,n-1)$-selector \cite[proof of Thm.~2.6]{Yao75}; he notes that the argument extends by induction to every $t$ that
is not a power of two \cite[Sec.~2.3.3]{Yao75}. In our orientation it follows the largest value.

\begin{lemma}\label{lem:prune}
If $t\ge 2$ and $n\ge t+1$, then $\Uh_t(n)\ge\Uh_{t-1}(n-1)+\cl{\lg\cl{n/t}}$.
\end{lemma}

\begin{proof}
Let $N$ be an optimal $(t,n)$-selector. Give line $i$ a value larger than all other inputs; this maximum stays the
maximum, each comparator that meets it moves it to its upper line, and it ends on an output line. Call the comparators
that meet it the \emph{upper path} of $i$, and its length $L^+(i)$. The upper paths of the $n$ lines end on the $t$
output lines, so at least $\cl{n/t}$ of them end on the same output line. Two upper paths that meet at a comparator
coincide from there on, so these paths form a binary tree, with the comparators on them as inner nodes and the input
lines as leaves, and $L^+(i)\ge\cl{\lg\cl{n/t}}$ for one of these lines $i$. Now argue as in the proof of
Lemma~\ref{lem:step}, with the maximum in place of the minimum: deleting the upper path of $i$ and renaming the lines
of the later comparators leaves a generalized network with $|N|-L^+(i)$ comparators that never uses line $i$, followed
by a permutation of the lines that takes line $i$ to an output line, and on the other $n-1$ lines this network moves
the $t-1$ largest of its inputs to $t-1$ fixed lines. By Lemma~\ref{lem:gen},
$\Uh_{t-1}(n-1)\le|N|-L^+(i)\le\Uh_t(n)-\cl{\lg\cl{n/t}}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:general}]
Let $m=n-t+2^k$, so that $m\ge 2^k+1$. Lemma~\ref{lem:prune} is an inequality between least sizes: as in the 
proof of Lemma~\ref{lem:step}, the pruned network, which has generalized comparators and new output lines, is
compared with $\Uh_{t-1}(n-1)$ through Lemma~\ref{lem:gen}. So the lemma can be applied repeatedly, and at
$(t-i,n-i)$ for $i=0,\dots,t-2^k-1$ it gives
\[
\Uh_t(n)\ge\Uh_{2^k}(m)+\sum_{i=0}^{t-2^k-1}\cl{\lg\cl{\tfrac{n-i}{t-i}}}.
\]
If $2\le k\le 4$, Theorem~\ref{thm:alek} gives $\Uh_{2^k}(m)\ge(k+1)(m-2^k)+k-1$, if $k\ge 5$,
Theorem~\ref{thm:pow2plus} gives $\Uh_{2^k}(m)\ge(k+1)(m-2^k)+2k-5$, and if $k=1$, Alekseev's bound gives
$\Uh_2(m)\ge 2(m-2)$; in each case this is $(k+1)(n-t)+k-1+\delta_k$. This proves the first inequality. For the second, each term
of the sum is at least $1$, since $n-i>t-i$, and $k+1=\cl{\lg(t+1)}$, since $2^k\le t<2^{k+1}$. By
Lemma~\ref{lem:gen}, both bounds hold as well for generalized networks that move the $t$ largest values to any $t$
fixed lines.
\end{proof}

\begin{corollary}\label{cor:u4}
$\Uh_4(n)\ge 3n-11$ for every $n\ge 5$, with equality at $n=5$. Hence $\Uh_4(n)$ is $3n-11$ or $3n-10$ for every 
$n\ge 6$.
\end{corollary}

\begin{proof}
The bound is Theorem~\ref{thm:alek} for $t=4$, and $\Uh_4(5)=\Uh_1(5)=4$. For $n\ge 6$ the bound of Knuth's exercise
\cite[answer to exercise 5.3.4--20(b)]{KnuErr} gives $\Uh_4(n)\le 3n-10$.
\end{proof}

By \eqref{eq:waste}, Knuth's expected equality $\Uh_4(n)=3n-10$ says that $\sigma+\varepsilon\ge 2$ for every 
$(4,n)$-selector with $n\ge 6$, while the proof of Theorem~\ref{thm:alek} gives $\sigma+\varepsilon\ge 1$, and by
Proposition~\ref{prop:wsharp} the weight model allows $\sigma+\varepsilon=1$. Theorem~\ref{thm:u4} proves
$\sigma+\varepsilon\ge 2$ for $6\le n\le 12$; the step from $1$ to $2$ uses structure of the networks that the
weights do not record.

\begin{remark}\label{rem:sharp}
The proof of Theorem~\ref{thm:alek} works for every $t\ge 2$ with the sets $Q_j$ for $1\le j\le\fl{\lg(2t/3)}$, 
which are the sets $Q_j$ inside $\{2,\dots,t\}$. Lemma~\ref{lem:classes} holds for every $t$, and a weight that ends at
$t+1$ passes through every level up to $\cl{\lg(t+1)}$, which exceeds $\fl{\lg(2t/3)}$. A single potential therefore gives
$\Uh_t(n)\ge(n-t)\cl{\lg(t+1)}+\fl{\lg(2t/3)}$ for $t\ge 2$ and $n\ge t+1$. It equals the second bound of
Corollary~\ref{cor:general} for $t=2,3,4,8,16$, and is weaker for every other $t$.
\end{remark}

\section{Exhaustive search}\label{sec:search}

By Lemmas~\ref{lem:gen} and~\ref{lem:lb}, $\Uh_t(n)>D$ follows from a breadth-first search over the sets reachable from
$V_{n,t}$: layer $k$ holds the states reachable with $k$ generalized comparators, up to a permutation of the lines, and
a state in layer $k$ is discarded when $k+\max(\live(S)-t,\cl{\lg|S|})>D$. If no layer up to $D$ contains a singleton,
then $\Uh_t(n)>D$. Two states may be merged only if one is a permutation of the other, and each program uses a
merge test that never merges any other states.

Two programs, written independently, compute $\Uh_t(n)$ this way. We call them B and C, after their folders in the
supplement~\cite{Supp}, which also holds their logs. Program~B merges states that are permutations of each other after sorting the lines by an
invariant. Program~C was written from the definition alone, without access to
Program~B; it uses its own canonical forms, the bound of Lemma~\ref{lem:lb}, and a checkpointed, multithreaded variant
for the largest cases. Table~\ref{tab:runs} lists the values each program gives. For $\Uh_4(12)$, Program~B's search
ran under a new \emph{parallel driver}, which runs it on several threads with the same states, merge test and moves as
Program~B. We compared the driver's output at every depth with that of the sequential program for $t=3$ with
$10\le n\le 12$ and for $t=4$ with $8\le n\le 11$; the two agree.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llp{0.46\textwidth}@{}}
\toprule
value & programs & largest run \\
\midrule
$\Uh_2(n)=2n-4$, $3\le n\le 10$ & C, and B for $n=8,9$ & --- \\
$\Uh_3(n)$, $4\le n\le 10$ & C, and B for $6\le n\le 10$ & --- \\
$\Uh_3(11)=20$ & B, C & B: $7.2$\,s, $314{,}518$ states; C: $25.4$\,s \\
$\Uh_3(12)=22$ & B, C & B: $74.9$\,s, $2{,}349{,}706$ states; C: $243.4$\,s, largest layer $460{,}255$ \\
$\Uh_3(13)=24$ & B & $2{,}131.5$\,s, $18{,}962{,}336$ states \\
$\Uh_4(n)$, $n=8,9,10$ & B, C & at $n=10$, B: $34.1$\,s, $1{,}553{,}147$ states; C: $199.2$\,s, largest layer $397{,}180$ \\
$\Uh_4(11)=23$ & B, C & B: $3{,}421.5$\,s, $48{,}814{,}192$ states; C: $149.1$\,s on $90$ threads, $45{,}358{,}610$ states \\
$\Uh_4(12)=26$ & B, C & B: $868.9$\,s on $190$ threads, $1{,}908{,}917{,}869$ states; C: $7{,}723.4$\,s on $90$ threads, $1{,}806{,}537{,}098$ states, largest layer $486{,}241{,}921$ \\
\bottomrule
\end{tabular}
\caption{The searches, with the figures of the runs logged in the supplement. Times are for one core unless stated.
The two programs count states differently.}
\label{tab:runs}
\end{table}

For the values used in the proofs of Theorems~\ref{thm:u3} and~\ref{thm:u3low}, and for $\Uh_4(n)$ with $6\le n\le 10$,
a separate generator writes the states of the search, with their depths, as a certificate. A certificate is
\emph{closed} if it contains $V_{n,t}$ at depth $0$, no state is a singleton, and every move from a state of depth
$d<D$ leaves the state unchanged, or leaves a set that needs more than $D-d-1$ further comparators by
Lemma~\ref{lem:lb}, or gives a relabeling of a state of depth at most $d+1$. A closed certificate proves $\Uh_t(n)>D$. The certificate for
$\Uh_3(7)>10$ has $191$ states, and the one for $\Uh_3(11)>19$ has $210{,}535$. A separate program,
which shares no code with the generator, checks that the certificates are closed.

\section{Proofs of the theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:u3}]
Write $Y(n)=2n-5+\fl{\lg(n-3)}$. Then $Y(n)-Y(n-1)=3$ if $n-3$ is a power of two, and $2$ otherwise. We have
$\Uh_3(4)=\Uh_1(4)=3=Y(4)$ and $\Uh_3(5)=\Uh_2(5)=6=Y(5)$. The searches show that $\Uh_3(7)\ge 11=Y(7)$ and
$\Uh_3(11)\ge 20=Y(11)$. By Lemma~\ref{lem:step}, $\Uh_3(n)\ge\Uh_3(n-1)+2$, which covers every other $n\le 18$: the
next size with $n-3$ a power of two is $19$. So $\Uh_3(n)\ge Y(n)$ for $4\le n\le 18$, and Yao's networks show that
equality holds. The searches of Table~\ref{tab:runs} agree for $n\le 13$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:u3low}]
$\Uh_3(n)\ge\Uh_3(11)+2(n-11)=2n-2$ by Lemma~\ref{lem:step}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:u4}]
For $n=6,7$ see Section~\ref{sec:intro}. For $8\le n\le 12$ Programs~B and~C find no $(4,n)$-selector with fewer than
$3n-10$ comparators (for $n=12$, Program~B under its parallel driver), and the networks of Section~\ref{sec:upper} have $3n-10$ comparators.
\end{proof}

Thus $\Uh_4(n)=8,11,14,17,20,23,26$ for $n=6,\dots,12$: Knuth's bound $3n-10$, one more than the bound of
Theorem~\ref{thm:alek} and two more than Alekseev's bound $3(n-4)$. 

\section{The sizes $2^j+3$}\label{sec:blocks}

\begin{proposition}\label{prop:blocks}
Let $M\ge 4$. Then $\Uh_3(n)=2n-5+\fl{\lg(n-3)}$ for all $4\le n\le M$ if and only if $\Uh_3(m)\ge\Uh_3(m-1)+3$ for
every $m=2^j+3$ with $5\le m\le M$.
\end{proposition}

\begin{proof}
The base is $\Uh_3(4)=\Uh_1(4)=3=Y(4)$. For $n\ge 5$, $Y(n)-Y(n-1)$ is $3$ at the sizes $m=2^j+3$ and $2$ otherwise,
and by Lemma~\ref{lem:step}, $\Uh_3(n)-\Uh_3(n-1)\ge 2$. If the step is at least $3$ at every such $m\le M$, induction
from $n=4$ yields $\Uh_3(n)\ge Y(n)$ for $4\le n\le M$; conversely, if $\Uh_3=Y$ on $4\le n\le M$, the step at each such
$m$ is $3$. The upper bound $\Uh_3(n)\le Y(n)$ for all $n\ge 4$ is Yao's construction \cite[Thm.~2.7]{Yao75}; we
checked the networks explicitly only for $n\le 18$ (Section~\ref{sec:upper}).
\end{proof}

Yao's question is therefore whether $\Uh_3$ grows by three at every size $2^j+3$. This holds for $m=5,7,11$. At $m=19$ we know
only $\Uh_3(19)\in\{36,37\}$, and the number of states that Program~B keeps grows by a factor of about $8$ from $n=12$ to
$n=13$ (Table~\ref{tab:runs}), which puts the search out of reach at $n=19$.

Suppose $\Uh_3(m)=\Uh_3(m-1)+2$ for some $m=2^j+3$, and let $N$ be an optimal $(3,m)$-selector. By the proof of
Lemma~\ref{lem:step}, every minimum path of $N$ has length at most $2$, some has length $2$, and deleting it leaves an
optimal $(3,m-1)$-selector $N'$. By Lemma~\ref{lem:gen} we may treat $N$ and $N'$ as generalized networks. After
renaming lines, $N$ then arises from $N'$ by \emph{inserting} a line $z$ with two comparators. We number the
comparators of $N'$ by \emph{times} $1,2,\dots$; then $z$ meets a line $x$ just before the comparator at time $p_1$ of
$N'$ and a line $y$ just before time $p_2\ge p_1$, and at both new comparators $z$ keeps the
smaller value. Let $O'$ be the set of the three lines on which $N'$ puts the three largest values. The following
criterion decides whether an insertion gives a selector.

A \emph{slot} of $N'$ is a pair $s=(l,\tau)$ of a line $l$ and a time $\tau$, meaning line $l$ just before the comparator
at time $\tau$ (or at the end). For a pair $\{p,q\}$ of lines, run $N'$ on the input with ones on $p$ and $q$. Let
$\Ones(s)$ be the set of pairs for which line $l$ holds a $1$ at time $\tau$. A pair outside $\Ones(s)$ is \emph{good}
at $s$ if an extra $1$ put on line $l$ at time $\tau$ ends, together with the other two, on the lines $O'$, and
\emph{bad} otherwise. Let $\Good(s)$ be the set of pairs good at $s$.

\begin{proposition}[slot criterion]\label{prop:slot}
The insertion of $z$ at the slots $(x,p_1)$ and $(y,p_2)$ gives a $(3,m)$-selector if and only if no pair is bad at
$(x,p_1)$ and $\Ones(x,p_1)\subseteq\Good(y,p_2)$.
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:layer} and~\ref{lem:gen} only inputs of weight $3$ matter. If $z$ holds a $0$, both new comparators
leave the other value in place and the network runs as $N'$. Otherwise the input is $z$ together with a pair $\{p,q\}$,
and $N'$ runs on $\{p,q\}$ undisturbed until $z$ meets a line holding a $0$. If line $x$ holds a $0$ at time $p_1$, the
$1$ of $z$ moves to $x$ there and the run succeeds if and only if the pair is good at $(x,p_1)$. If line $x$ holds a
$1$, $z$ keeps its $1$ until time $p_2$. If line $y$ then holds a $0$, the run succeeds if and only if the pair is good
at $(y,p_2)$. If line $y$ holds a $1$, the $1$ of $z$ stays on $z$ to the end, and $z$ is not one of the three output
lines: the minimum of any input, entered on $z$, ends on $z$, and it is not among the three largest. These three cases
are exhaustive.
\end{proof}

Hence $\Uh_3(2^j+3)\ge\Uh_3(2^j+2)+3$ if and only if, in every optimal $(3,2^j+2)$-selector, for every slot $(x,p_1)$
without bad pairs and every slot $(y,p_2)$ with $p_2\ge p_1$, some pair of $\Ones(x,p_1)$ is not good at $(y,p_2)$. We
checked this exhaustively at $m=7$ and on samples at $m=11$ (Table~\ref{tab:insert}). The margin is one pair: in each
of the $7{,}245$ networks at $m=7$ and of $400$ sampled networks at $m=11$, the least number of pairs of $\Ones(x,p_1)$
that are not good at $(y,p_2)$, over all such pairs of slots, is exactly $1$. Between the sizes $2^j+3$, by contrast,
many insertions succeed.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
insertions into & networks & insertions & selectors \\
\midrule
all optimal $(3,5)$-selectors & $3{,}450$ & $2{,}415{,}000$ & $22{,}935$ \\
all optimal $(3,6)$-selectors & $7{,}245$ & $11{,}736{,}900$ & $0$ \\
random optimal $(3,7)$-selectors & $2{,}000$ & $7{,}644{,}000$ & $71{,}552$ \\
random optimal $(3,10)$-selectors & $2{,}000$ & $34{,}200{,}000$ & $0$ \\
\bottomrule
\end{tabular}
\caption{Insertions of a line with a minimum path of length $2$ into optimal $(3,m-1)$-selectors, counted by brute
force; the criterion of Proposition~\ref{prop:slot} gives the same counts for the first two rows. Standard networks
are counted up to the order of commuting comparators.}
\label{tab:insert}
\end{table}

\begin{conjecture}\label{conj:slot}
For every $j\ge 1$, in every optimal $(3,2^j+2)$-selector, for every slot $(x,p_1)$ without bad pairs and every slot
$(y,p_2)$ with $p_2\ge p_1$, some pair of $\Ones(x,p_1)$ is not good at $(y,p_2)$. Equivalently, Yao's upper bound in
\eqref{eq:yao} is exact for all $n\ge 4$.
\end{conjecture}

The same reduction works for $t=4$, where it has to use the size of the networks (Remark~\ref{rem:nostructural}).

\begin{proposition}\label{prop:sizeaware}
$\Uh_4(n)=3n-10$ for all $n\ge 6$ if and only if, for every $n\ge 8$, every $(4,n)$-selector in which every minimum path
has length at most $2$ has at least $3n-10$ comparators. Likewise, Yao's upper bound is exact for all $n\ge 4$ if and only
if, for every $m=2^j+3\ge 19$, every $(3,m)$-selector in which every minimum path has length at most $2$ has at least
$2m-5+j$ comparators.
\end{proposition}

\begin{proof}
One direction is clear. For the other, recall $\Uh_4(6)=8$ and $\Uh_4(7)=11$, and let $n\ge 8$ be the least size with
$\Uh_4(n)<3n-10$. Here the upper bounds are needed: by the bound of Knuth's exercise
\cite[answer to exercise 5.3.4--20(b)]{KnuErr}, $\Uh_4(n-1)\le 3(n-1)-10$, so by minimality
$\Uh_4(n-1)=3n-13$, equal to the formula. Lemma~\ref{lem:step} then implies $\Uh_4(n)\ge 3n-11$, hence
$\Uh_4(n)=3n-11=\Uh_4(n-1)+2$. A minimum path of length $3$ or more in an optimal $(4,n)$-selector would leave, by the
proof of Lemma~\ref{lem:step}, a $(4,n-1)$-selector with fewer than $\Uh_4(n-1)$ comparators. So every minimum path of
this network has length at most $2$, and it has $3n-11$ comparators. For $t=3$, let $m$ be the least size with
$\Uh_3(m)<Y(m)$. By Proposition~\ref{prop:blocks} it has the form $2^j+3$, and $m\ge 19$ by Theorem~\ref{thm:u3}.
By Yao's construction and minimality, $\Uh_3(m-1)=Y(m-1)=Y(m)-3$, so $\Uh_3(m)=Y(m)-1=\Uh_3(m-1)+2$, and the same
argument applies.
\end{proof}

In this restricted class an exact search is cheaper, and two independently written programs give the same results:
there is no $(4,5)$- or $(4,6)$-selector with every minimum path of length at most $2$, the least one for $(4,7)$ has $11=3\cdot7-10$
comparators, and for $(3,6)$ and $(3,7)$ the least sizes are $8$ and $11$, as without the restriction.

\section{Lead-pattern potentials for selecting three}\label{sec:ltp}

The lead-pattern potentials of~\cite{LTP} also give lower bounds for selection. We use them only for $t=3$, with $P$
the set of the $0$-$1$ inputs of weights $2$ and $3$; every statement of this section is for this $P$. Run a network on all inputs of $P$ at once: each line then carries the
set of inputs on which it holds a $1$, an up-set of $P$ (in~\cite{LTP}, the \emph{pattern} of the wire segment, or
\emph{lead}, between two comparators, on which the potentials are defined), and a comparator $[a{:}b]$ replaces the sets $f$ on line $a$
and $g$ on line $b$ by $f\cap g$ and $f\cup g$. A cover of $P$ is a pair $u\subset v$ of an input $u$ of weight $2$
and an input $v$ of weight $3$; a set $f$ carries it if $v\in f$ and $u\notin f$. At every moment each cover is carried
by exactly one line, since the number of lines whose set contains a given input is its weight; so the two lines of a
comparator carry disjoint sets of covers, as for merging \cite[Lemma~3.3]{LTP}.

Let $w$ be a function on the up-sets of $P$ with $w(\emptyset)=0$ that is invariant under permutations of the lines,
and suppose
\[
\defect_w(f,g)=w(f\cup g)+w(f\cap g)-w(f)-w(g)\le 1
\]
for all incomparable up-sets $f,g$ that carry disjoint sets of covers. Then each comparator raises
$\sum_{\text{lines}}w$ by at most $1$. At the start line $c$ carries $X_c=\{u\in P:c\in u\}$. At the end of a
$(3,n)$-selector, the $n-3$ lower lines carry $\emptyset$, and the three output lines carry $L_3\cup A_1$,
$L_3\cup A_2$, $L_3\cup A_3$, where $L_3$ is the set of inputs of weight $3$ and every input of weight $2$ lies in exactly
two of the sets $A_r$. Hence every $(3,n)$-selector has at least
\[
\min_{A}\sum_{r=1}^3 w(L_3\cup A_r)\;-\;n\,w(X_0)
\]
comparators, the minimum taken over these arrangements. The largest such bound for this $P$, $\LTP(3,n)$, is the optimum of a
linear program in the values of $w$ and two more variables: maximize $z_{\mathrm{out}}+z_{\mathrm{low}}-n\,w(X_0)$ subject
to the defect inequalities, $z_{\mathrm{out}}\le\sum_{r=1}^3 w(L_3\cup A_r)$ for every arrangement $A$, and
$z_{\mathrm{low}}\le(n-3)\,w(\emptyset)=0$ for the lower lines.

\begin{proposition}\label{prop:ltp}
$\LTP(3,n)=3,6,8$ for $n=4,5,6$, which equals $\Uh_3(n)$, and $\LTP(3,7)\le 10<11=\Uh_3(7)$.
\end{proposition}

For $n=4,5,6$ the lower bounds are rational potentials, checked in exact arithmetic against every row of the program,
and the upper bounds are exact dual solutions that use only rows coming from comparators of actual selectors and actual
final arrangements. For $n=7$ an exact dual solution with ten rows proves the bound: eight defect rows taken from
comparators of optimal $(3,7)$-selectors (one with multiplier $3$), one row for a final arrangement, and one row for
the lower lines. Each potential and each dual solution is checked by two independent programs. By
Proposition~\ref{prop:ltp}, lead-pattern potentials on this set $P$ cannot prove $\Uh_3(7)=11$, although potentials
of this kind settle small merging problems \cite{LTP}. We have not tested other sets $P$ or other values of $t$; the
full program for $n=7$ is out
of reach already on these two weights, whose up-sets number $75{,}268{,}594{,}037$.

\section{Formal verification}\label{sec:lean}

The selection results are also proved in Lean~4~\cite{Lean4}, using only its core library; the development is archived
at~\cite{LeanRec}. In the Lean development, a standard network selects the $t$ largest if it moves the $t$ largest of
every input of natural numbers to the top $t$ lines. The $0$-$1$ reduction of Lemma~\ref{lem:layer} and the untangling of
generalized networks are proved there. Table~\ref{tab:lean} gives the status of each result: proved by the kernel
alone, with only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; proved through compiled
checks, which add auxiliary axioms and rely on the Lean compiler; or not formalized.

The upper bounds of Theorems~\ref{thm:u3} and~\ref{thm:u4} are checked on all $2^n$ inputs. The lower bounds of
Theorems~\ref{thm:u3} and~\ref{thm:u3low}, and of Theorem~\ref{thm:u4} for $n\le 10$, come from the closed certificates
of Section~\ref{sec:search} and from Lemma~\ref{lem:step}. For $\Uh_3(n)$ with $n=4,5,7$ and $\Uh_4(n)$ with $n=6,7$, the certificate stores, for each state
and each move, the state that the move leads to and the permutation of the lines that relabels it, and the kernel
checks each relabeling. For $\Uh_3(11)$ and $\Uh_4(n)$ with $n=8,9,10$, compiled checks (\texttt{native\_decide})
compute canonical forms instead: $22$ calls for $\Uh_3(11)$ and $16$, $19$, $32$ for $n=8,9,10$, each adding one
auxiliary axiom. In a test, a copy of a certificate with one stored permutation changed is rejected.

{\emergencystretch=3em The bounds of Section~\ref{sec:weights} are in four modules. \texttt{LTP/\allowbreak Select/\allowbreak Alek2.lean} 
proves Theorem~\ref{thm:alek} as \texttt{select\_lower\_pow2}, its case $t=8$ as \texttt{U8\_lower\_4n\_sub\_30}, and
the bound of Remark~\ref{rem:sharp} as \texttt{select\_lower\_classes}.
\texttt{LTP/\allowbreak Select/\allowbreak Alek5.lean} proves Theorem~\ref{thm:pow2plus} as \texttt{select\_lower\_pow2\_band}, its
case $t=64$ as \texttt{U64\_lower\_7n\_sub\_441}, and the second bound of Corollary~\ref{cor:general} for $t\ge 16$ as
\texttt{select\_lower\_general\_band}. \texttt{LTP/\allowbreak Select/\allowbreak Alek.lean} proves the case $t=4$ as \texttt{U4\_lower\_3n\_sub\_11}, and the
bound $\Uh_t(n)\ge(n-t)\cl{\lg(t+1)}+1$ for $t\ge 3$ as \texttt{select\_lower\_alek\_succ}.
\texttt{LTP/\allowbreak Select/\allowbreak MaxStep.lean} proves the second bound of Corollary~\ref{cor:general}
for $t<16$ as \texttt{select\_lower\_general}. In both proofs of that bound the pruning steps remove at least one
comparator each, where Lemma~\ref{lem:prune} removes $\cl{\lg\cl{n/t}}$.\par}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.5\textwidth}@{}}
\toprule
result & status in Lean \\
\midrule
Lemma~\ref{lem:step} & kernel only \\
Theorem~\ref{thm:u3}, $4\le n\le 10$ & kernel only \\
Theorem~\ref{thm:u3}, $11\le n\le 18$ & compiled checks \\
Theorem~\ref{thm:u3low} & compiled checks \\
Theorem~\ref{thm:u4}, $n=6,7$ & kernel only \\
Theorem~\ref{thm:u4}, $n=8,9,10$ & compiled checks \\
Theorem~\ref{thm:u4}, $n=11,12$ & the bound $3n-11$ kernel only; the lower bound $3n-10$ not formalized \\
Theorem~\ref{thm:alek}, with its cases $t=4,8$ & kernel only \\
Theorem~\ref{thm:pow2plus}, with its case $t=64$ & kernel only \\
Theorem~\ref{thm:bands}; Remark~\ref{rem:LB} & not formalized \\
Proposition~\ref{prop:wsharp} & not formalized \\
Corollary~\ref{cor:general}, second bound & kernel only \\
Corollary~\ref{cor:general}, first bound; Lemma~\ref{lem:prune} & not formalized \\
Corollary~\ref{cor:u4} & the bound $3n-11$ kernel only; $\Uh_4(5)=4$ and the upper bound for $n\ge 13$ not formalized \\
Remark~\ref{rem:sharp} & kernel only \\
Remark~\ref{rem:nostructural}; Sections~\ref{sec:blocks} and~\ref{sec:ltp} & not formalized \\
\bottomrule
\end{tabular}
\caption{The status of each result in the Lean development. The upper bounds of Theorems~\ref{thm:u3}
and~\ref{thm:u4} are proved by the kernel alone for every $n$ in their ranges; the compiled checks are those of the
lower bounds. The single Lean statements of Theorem~\ref{thm:u3} and of $\Uh_4(n)=3n-10$ for $6\le n\le 10$ use the
compiled checks; the rows marked kernel only rest on the statements for single values of $n$ and on
Lemma~\ref{lem:step}.}
\label{tab:lean}
\end{table}

\section*{Open questions}

Yao's question on $\Uh_3(n)$ is open from $n=19$ on, where $\Uh_3(19)$ is $36$ or $37$. Knuth's expected equality 
$\Uh_4(n)=3n-10$ is open for every $n\ge 13$, where $\Uh_4(n)$ is $3n-11$ or $3n-10$. At powers of two $t\ge 8$ we do
not know how far Theorems~\ref{thm:alek}--\ref{thm:bands} are from $\Uh_t(n)$. In the weight model the least value
of $\sigma+\varepsilon$ is known for $k\le 6$; for larger $k$ we know only the lower bound $k-1+\LB(k)$ of
Theorem~\ref{thm:bands}, and not how fast this least value grows.

\section*{Data availability}

The supplement~\cite{Supp}, \href{https://doi.org/\suppdoi}{doi:\suppdoi}, contains both search programs, with
their logs, and the parallel driver used for $\Uh_4(12)$; Yao's networks and the optimal $(4,n)$-selectors, with
independent checkers; the two programs for the restricted searches of Section~\ref{sec:blocks}, and the data of
Table~\ref{tab:insert}; the potentials and dual solutions of Section~\ref{sec:ltp}, with two checkers each; the
checks of Section~\ref{sec:weights}, among them a replay of its sequences, two computations of $\LB(k)$ and the
searches in the weight model; and a separate check that the certificates of 
Section~\ref{sec:search} are closed. Its README explains how to re-run each check. The Lean development of Section~\ref{sec:lean}, with these certificates, is archived at~\cite{LeanRec},
\href{https://doi.org/\leandoi}{doi:\leandoi}.

\bibliographystyle{amsplain}
\bibliography{refs_sel}

\end{document}

%% file: ids.tex
\newcommand{\pubdate}{30 October 2026}

\newcommand{\suppdoi}{10.5281/zenodo.23801197}
\newcommand{\leandoi}{10.5281/zenodo.23801200}